\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6.37in,textheight=9in,headsep=17pt,centering]{geometry}
\usepackage{booktabs,enumitem,array,tabularx,microtype,tikz,needspace}
\DeclareMicrotypeSet[expansion]{manuscript}{encoding={T1,TS1},family={rm*,sf*}}
\UseMicrotypeSet[expansion]{manuscript}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{18364F}
\definecolor{sea}{HTML}{00655F}
\definecolor{steel}{HTML}{405A6C}
\definecolor{brick}{HTML}{9D431B}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries\color{ink}\@title\par\end{center}}
\renewcommand{\@captionfont}{\normalfont\small}
\renewcommand{\@captionheadfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.12\baselineskip plus 4pt minus 2pt}{.62\baselineskip}%
  {\normalfont\large\scshape\centering\color{ink}}}
\makeatother
\usepackage[colorlinks,linkcolor=ink,urlcolor=sea,citecolor=sea,bookmarksnumbered,
  pdfdisplaydoctitle,pdftitle={Gaussian Fluctuations of Rooted SLE at a Critical Perimeter},
  pdfauthor={Da Wu},pdfsubject={A central limit theorem for chordal length and the selection of stationary circles},
  pdfkeywords={Liouville quantum gravity, Gaussian fluctuations, natural parametrization, conformal welding, SLE}]{hyperref}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\newtheoremstyle{result}{9pt plus 2pt minus 2pt}{7pt plus 2pt minus 2pt}
  {\itshape}{}{\color{ink}\bfseries}{.}{.48em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\kap}{\kappa}

\newcommand{\cH}{\mathcal H}

\newcommand{\crad}{\operatorname{crad}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em #1}}
\newcommand{\contentsrow}[2]{\ref{#1}&\hyperref[#1]{#2}&\pageref{#1}\\}

\newcommand{\nroot}{\mathfrak n}
\newcommand{\HH}{\mathbb H}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\e}{\mathrm e}

\newcommand{\Nor}{\mathcal N}
\newcommand{\pr}{\mathsf P}
\newcommand{\one}{\mathbf 1}

\newcommand{\ee}{\mathbf e}
\newcommand{\nn}{\mathbf n}

\newcommand{\wh}{\widehat}
\newcommand{\ol}{\overline}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\tight}{O_{\PP}}
\title[Gaussian Fluctuations of Rooted SLE]{Gaussian Fluctuations of Rooted SLE\\ at a Critical Perimeter}
\author{Da Wu}
\date{29 December 2026}
\begin{document}
\begin{abstract}
Consider the quantum perimeter of a rooted SLE loop on an independent
Liouville sphere. Near a smooth stationary circle the limiting
perimeter density has a local jump. We study the displacement of
the minimum when a rough loop is translated and rotated. We obtain
a centered Gaussian limit using the local loop estimates of
a companion manuscript. Its variance is the squared norm of
a fractional integral of the normal derivative of the classical
length density, divided by the squared perimeter. The companion
density formula then gives exactly half the jump at the critical
length for a smooth strictly separating minimum. We also give a chordal central limit theorem for smooth
tests of conformal Minkowski content. The proof uses its Green
martingale and a length mark placed far along the limiting line.
\end{abstract}
\maketitle
\begin{center}\small\renewcommand{\arraystretch}{1.07}
\begin{tabular*}{.95\linewidth}{@{}r@{\hspace{1.1em}}l@{\extracolsep{\fill}}r@{}}
\toprule
\multicolumn{2}{@{}l}{\textsc{Contents}}&\textsc{Page}\\ \midrule
\contentsrow{intro}{Introduction and Main Results}
\contentsrow{green}{The Chordal Green Martingale}
\contentsrow{unit}{The Length Unit Under a Content Mark}
\contentsrow{arm}{A Whole-Plane Arm on Many Scales}
\contentsrow{strip}{The Slit Domain in Logarithmic Coordinates}
\contentsrow{sum}{First Variations of the Two Arms}
\contentsrow{far}{Sending the Mark to Infinity}
\contentsrow{critical}{The Critical Perimeter}
\contentsrow{tests}{Checks and Limitations}
&\hyperref[refs]{References}&\pageref{refs}\\
\bottomrule
\end{tabular*}\end{center}

\section{Introduction and Main Results}\label{intro}
A level curve can shrink to a point at a minimum and still
contribute a positive density. How much of this density do we
see at the minimum when the curve is random?

Put the root at infinity. The circles through it become lines
$L$ parametrized by angle and offset. For a positive classical
length density $\rho$ write
\[
                  F(L)=\int_L\rho(w)\,|{\dd w}|.
\]
Suppose $L$ strictly separates two anchors $A,B$ and $F$ has a
smooth minimum $l_0$ there with positive definite Hessian $H$.
In the experiment below the local density jumps from zero to
\begin{equation}\label{jump}
             J_L=\frac{\pi}{|A-B|\sqrt{\det H}} .
\end{equation}
The factor $2\pi/\sqrt{\det H}$ comes from integrating a quadratic
form in polar coordinates. The mass of oriented lines separating
the anchors in the specified order is $2|A-B|$.

The companion paper \cite{circle} reduces the question to a
fluctuation of the minimum over motions of the loop. If we replaced
the loop by a graph with small slope, the first variation of
ordinary length would suffice. An SLE trace of positive parameter
has infinite ordinary length. We begin with a statement for its
natural measure.

\subsection{A Chordal Fluctuation}
Write $\kap=\gamma^2$, $d=1+\kap/8$, and let $\eta$ be chordal
$\mathrm{SLE}_\kap$ from $0$ to $\infty$ in $\HH$, with capacity
$2t$ and driving function $\gamma B_t$ for standard Brownian motion
$B$. All limits are as $\gamma\downarrow0$. Let $m_\eta$ be the
one-sided conformal Minkowski content of Powell and Sep\'ulveda
\cite[Theorem 1.1]{ps}, obtained by restricting to one side and
taking the vague limit of
$u^{d-2}\one_{\{\crad(z,\HH\setminus\eta)<u\}}\dd^2z$.
Use the normalization
\begin{equation}\label{norm}
   N_\eta=b_\kap m_\eta,\qquad
   b_\kap=(4-\kap)(1-\kap/8)/2 .
\end{equation}
The two sides agree. This unit corresponds to the
power renormalization of the ambient field in plane coordinates.
\begin{theorem}[Chordal Length]\label{chord}
For $f\in C_c^2(\HH)$, on a common Brownian motion,
\begin{align}
 \frac{N_\eta(f)-\int_0^\infty f(iv)\dd v}{\gamma}
    &\longrightarrow\int_0^\infty R_f(t)\dd B_t\quad\text{in }L^2,
        \label{clt}\\
 R_f(t)&=\int_{2\sqrt t}^\infty
                  \sqrt{1-4t/v^2}\,\partial_x f(iv)\dd v .\label{R}
\end{align}
The assertion holds jointly for finitely many tests. On a fixed
compact support the standard deviation of $N_\eta(f)$ is at most
$C\gamma\|f\|_{C^1}$. The error in the mean before division by
$\gamma$ is bounded by $C\kap\|f\|_{C^2}$.
\end{theorem}

\lead{Proof sketch.}
The marked Green identity in Lemma~\ref{dual} computes the
Brownian coefficient without differentiating through a swallowed
point. Moving a derivative onto the inverse map leaves a kernel
concentrated near the imaginary axis. Lemma~\ref{reverse} controls
the inverse derivative there for small heights and late times.
The coefficient converges in space-time $L^2$.

\lead{Consequence.}
A test even across the imaginary axis has zero fluctuation at
this scale. This applies to the radial tests used on either arm
of a loop after a conformal change of coordinates.
Theorem~\ref{chord} does not use a loop large deviation principle
or the companion paper.

\subsection{A Minimum over Rigid Motions}
Take Zhan's oriented loop measure $\nroot_\kap=\mu^1_\infty$
rooted at infinity \cite[Theorem 4.1]{zhan}. Use the round metric
$g(w)=4/(1+|w|^2)^2$. Write $Q_\eta$ for the mean intrinsic
boundary length under an independent scaled round Gaussian free
field (GFF) $\gamma X$ alone, and
\[
                    N_\eta=g^{-d/2}Q_\eta
\]
for its flat version in this chart. In a chordal chart it uses
\eqref{norm} times the deterministic factor $\e^{\kap c_0/8}$
of Lemma~\ref{cal}, arising from the round Wick convention. Let
$\rho=\sqrt g\,h$, where $h$ is a smooth positive conformal factor
off finitely many conical points. In a round chart at a pole
of order $a_i$ we assume $h\asymp r^{-a_i}$ with
$0<a_i<1$, and derivatives of order $j\le4$ bounded by
$C_j r^{-a_i-j}$. Infinity may be marked. Set $a_\infty=0$
if it is unmarked and $b=1-a_\infty>0$. At large radius
\begin{equation}\label{decay}
        |\nabla^j\rho(w)|\le C_j(1+|w|)^{-1-b-j},
                         \qquad 0\le j\le4 .
\end{equation}

For $n_\theta=(\cos\theta,\sin\theta)$ let $L_{\theta,s}$
have left side $n_\theta\cdot w>s$. Fix
$L=L_{\theta_0,s_0}$ missing the finite poles, with
$\nabla F(L)=0$ and $H=\nabla^2 F(L)>0$. Use tangent
$\ee=-i n_{\theta_0}$, normal $\nn=i\ee$, and
$L(u)=s_0\nn+u\ee$. Set
\begin{equation}\label{gdef}
    k(u)=\partial_{\nn}\rho(L(u)),\qquad
    \int_\R k(u)\dd u=\int_\R u k(u)\dd u=0 .
\end{equation}
These are the offset and angle derivatives. The tangential part
of the rotation integrates to zero.

Here is the local sampling of \cite[(9.2)]{circle}. For small $a>0$,
$|z|\le 4a$, put
\begin{align}
  T_z w&=\e^{iz_1}w+z_2 n_{\theta_0+z_1},\qquad z=(z_1,z_2),\nonumber\\
  f_\eta(z)&=\int (h\,g^{d/2})(T_z w)\dd N_\eta(w),
             \qquad \varphi_\eta=\log f_\eta .\label{motion}
\end{align}
Choose a continuous probability density $\omega$ of compact support
in $|z|<a$ and a small open loop neighborhood $U$ of the lines
$T_z^{-1}L$, $|z|\le a$, in based spherical uniform distance
modulo increasing reparametrization. Choose it so all moved loops
avoid fixed neighborhoods of the finite poles. For lines in
$\ol U$, the log length has a uniformly positive Hessian on
$|z|\le4a$ and a unique minimum $|z_*|<2a$ sending the line to $L$.
This follows by shrinking $a$ and then $U$.

Restrict to loops in $U$ satisfying
\begin{equation}\label{good}
 Q_\eta(B_g(x,r))\le C r^\beta,\quad
 c I\le D^2\varphi_\eta\le C I,\quad
 l_0/2\le f_\eta\le 2l_0,\quad |z_\eta|<3a ,
\end{equation}
where $\max_i a_i<\beta<1$, the first bound holds at all centers
and radii up to four, and $z_\eta$ minimizes $\varphi_\eta$
on the motion ball. Constants are fixed with slack as in
Section~\ref{far}. Normalize the following finite measure and set
\begin{equation}\label{sampling}
 \pi_\gamma(\dd\eta)\ \propto\
   \one_{\eqref{good},\,\eta\in U}
   \frac{\omega(z_\eta)}{\sqrt{\det D^2\varphi_\eta(z_\eta)}}
       \nroot_\kap(\dd\eta),\qquad
 D_{\gamma,L}=\frac{\varphi_\eta(z_\eta)-\log l_0}{\gamma}.
\end{equation}

\begin{theorem}[Displacement of a Stationary Line]\label{disp}
With the local inputs specified in Section~\ref{unit}, under
\eqref{sampling} we have
\begin{equation}\label{variance}
 D_{\gamma,L}\ \Longrightarrow\ \Nor(0,V_L),\qquad
 V_L=\frac1{l_0^2}\int_\R
    \left(\int_{-\infty}^v\sqrt{v-u}\,k(u)\dd u\right)^2\dd v .
\end{equation}
The variance is finite, independent of the admissible localization
and zero exactly when $k=0$. A normal law of variance zero denotes
the point mass at zero.
\end{theorem}
\lead{Proof sketch.}
Mark a point by flat length and use the two-arm description
of \cite{zhan}. The mark can be chosen far along $L$.
Lemmas~\ref{armbound} and \ref{chart} keep the first arm close
to a ray and control the conformal map of its complement.
Resampling the first arm gives a radial estimate by
Theorem~\ref{chord}. The other arm has a chordal fluctuation and
a change in its mean. The two cancellations in \eqref{gdef}
make this last change negligible as the mark recedes.
We first take $\gamma\to0$ at fixed mark range.

\lead{Consequence.}
At a line of reflection symmetry, the first order of the minimized
length vanishes. Even then, the sphere contributes a strictly
positive variance to the transition described below.

\subsection{At the Critical Length}
Take distinct finite anchors $A,B$ and normalize $\nroot_\kap$
on loops with $A$ on the left and $B$ on the right.
Independently take the heavy sphere of \cite[(1.1)]{circle},
with fixed distinct marks, orders $0<\chi_j=2a_j<2$,
$\delta=\sum_j\chi_j-4>0$ and cosmological constant
$\Lambda/\kap$, $\Lambda>0$. Write $\ell_\gamma$ for the common
quantum perimeter and $p_\gamma$ for its density. Use the continuous
conditional kernel of \cite[(6.7)]{circle}. Here $h$ is the
classical length factor of this sphere. Section~\ref{critical}
recalls the field conventions and gives the independent sphere
variance $\sigma_L^2>0$ in \eqref{spherevar}.

\begin{cor}[The Fraction of the Jump]\label{mainapp}
Assume the local and sphere inputs from \cite{circle} stated
in Sections~\ref{unit} and \ref{critical}. Suppose $L$ as in
Theorem~\ref{disp} strictly separates the anchors in the prescribed
order. For continuous bounded $b_0$ supported sufficiently close
to $L$ and every $l_\gamma\to l_0$,
\begin{align}
 &p_\gamma(l_\gamma)
      \E[b_0(\eta)\mid\ell_\gamma=l_\gamma]\nonumber\\
 &\qquad=J_L b_0(L)
   \Phi\left(\frac{\log(l_\gamma/l_0)}
                   {\gamma\sqrt{\sigma_L^2+V_L}}\right)+o(1),
                                                   \label{profile}
\end{align}
where $\Phi$ is the standard normal distribution function.
At $l_\gamma=l_0$ the local density contribution is $J_L/2$ for
a cutoff equal to one near $L$.

If $l_0$ is interior and all nonregular weak separators at that
length are such minima $L_j$, the limiting conditional law at
exact $l_0$ is
\begin{equation}\label{answer}
 \frac{\mathcal C^{\rm reg}_{l_0}
                  +\tfrac12\sum_j J_{L_j}\delta_{L_j}}
      {\mathcal C^{\rm reg}_{l_0}(1)+\tfrac12\sum_j J_{L_j}} .
\end{equation}
The regular measure and the meaning of nonregular are specified
in Section~\ref{critical}.
\end{cor}
\lead{Proof sketch.}
Proposition 18 and Corollary 19 of \cite{circle} reduce the
local density to a Gaussian distribution function evaluated at
a random displacement. Theorem~\ref{disp} gives the other Gaussian
in this convolution. Section~\ref{critical} proves uniformity in
the scaled displacement and adds the regular part.

\lead{Consequence.}
The fraction one half applies before normalizing the conditional
law. Formula \eqref{profile} also covers targets whose log distance
from $l_0$ is much greater than $\gamma$. It gives the two
different one-sided limits in the example of Section~\ref{tests}.

\subsection{Related Work and Dependence on Earlier Results}
Lawler and Rezaei \cite{lr} construct ordinary Minkowski content
and identify it with the natural parametrization. Powell and
Sep\'ulveda \cite{ps} give the conformal content, its conditional
first moment and its relation to quantum length. We use the
one-sided normalization throughout the chordal calculation.
In particular, convergence of a conversion factor without a rate
would be insufficient after dividing by $\gamma$.

The marked chordal decomposition is due to Zhan
\cite[Theorem 4.1]{decomp}. For loops, Zhan
\cite[\S2.2 and Theorem 4.1]{zhan} supplies the content
disintegration and the conditional laws of the two arms.
The small-noise estimates of Abuzaid and Peltola \cite{ap}
are used for fixed tolerances on radial paths. The first-order
estimate needed here comes from the angular equation and the
Green martingale. A trace LDP by itself does not supply it.
Hughes \cite[Theorem 1.4 and discussion on p.\ 5]{hughes}
studies a normalized welding law and raises the question of
natural parametrization. Fan and Tu \cite{ft} consider an
unrooted annulus restriction. We work with the local sampling
\eqref{sampling} at a fixed root.
The stationary minimum and its reduction to a scalar probability
are from the preprint \cite{circle}. We list
the inputs so the chordal statement, the loop calculation and
the conditioning step can be checked separately.

\section{The Chordal Green Martingale}\label{green}
This section proves Theorem~\ref{chord}. Let $g_t$ solve
$\partial_t g_t=2/(g_t-\gamma B_t)$ and put
$Z_t(z)=g_t(z)-\gamma B_t$, $F_t=Z_t^{-1}$. By
\cite[Definition 2.7 and Theorem 3.1, (3.2)]{ps} the future
conditional mean of $N_\eta$ has plane density
\begin{equation}\label{G}
 G_t(z)=|g_t'(z)|^{2-d}G(Z_t(z)),\qquad
 G(x+iy)=A_\kap y^{d-2}p_\kap(x/y),
\end{equation}
where
\[
 p_\kap(u)=(1+u^2)^{-(8/\kap-1)/2},\quad
 A_\kap=\frac{b_\kap 2^{d-2}}{\int_0^\pi\sin^{8/\kap}v\dd v}.
\]
The factor $1/2$ for one side cancels the two in the Green
constant. For each fixed $m\ge0$,
\begin{equation}\label{mass}
 \int_\R A_\kap p_\kap(u)\dd u=1+O(\kap),\qquad
 \int_\R |u|^m A_\kap p_\kap(u)\dd u=O_m(\gamma^m).
\end{equation}
Indeed the unnormalized second integral with power $m$ equals
$\mathrm B((m+1)/2,4/\kap-1-m/2)$. Use the beta integral also
in $A_\kap$ and the Gamma ratio asymptotic.
After $x=yu$, Taylor expansion about $x=0$ gives
\begin{equation}\label{expect}
      \left|\E N_\eta(f)-\int_0^\infty f(iy)\dd y\right|
                                  \le C\kap\|f\|_{C^2}
\end{equation}
on fixed compact supports in $\HH$. Odd terms vanish and
$y^{d-1}=1+O(\kap)$ on the relevant height interval.

\subsection{A Reverse Flow Estimate}
We need derivative control down to height zero, even though the
test is supported in the interior.
\begin{lemma}[Derivative of the Reverse Flow]\label{reverse}
Fix $\epsilon=1/10$. For each fixed moment order $p$ and all
sufficiently small $\kap$, the reverse flow at $w=x+iy$ has
a random variable $K\ge1$, with $\E K^p\le C_p$, such that,
writing $P_0=1+(x/y)^2$ and $s=\log(Y_t/y)$,
\begin{equation}\label{revbounds}
     |F_t'(w)|\le K P_0 \e^{-(1-\epsilon)s},
 \qquad t\le K P_0 y^2 \e^{(2+\epsilon)s}.
\end{equation}
Here $Y_t$ is the imaginary part of the reverse solution.
The bounds refer to its realization for a fixed terminal time $t$.
\end{lemma}
\begin{proof}
Reverse the increments of $B$ on $[0,t]$. Differentiating
$g_{t-r}\circ F_t-\gamma B_{t-r}$ gives the reverse equation
$dW_r=-2/W_r\dd r+\gamma\dd\wh B_r$, $W_0=w$, where
$\wh B_r=B_t-B_{t-r}$. Its terminal map is $F_t$.
Writing $W=X+iY$, change time to $s=\log(Y/y)$. For
$U=X/Y$ and $P=1+U^2$ the equations are
\begin{align*}
 \dd U&=-2U\dd s+\frac{\gamma}{\sqrt2}\sqrt P\dd W_s^*,&
 \dd r&=\tfrac12 y^2\e^{2s}P\dd s,\\
 \dd\log|\partial_w W|&=(-1+2U^2/P)\dd s,&
 \dd\log P&=\left(-4U^2/P+\frac{\kap}2\frac{1-U^2}P\right)\dd s
                 +\dd M_s ,
\end{align*}
where $W^*$ is Brownian motion and
$\dd\langle M\rangle_s=2\kap U^2/P\dd s$.
For $a>0$ the supremum of $M_s-a\langle M\rangle_s/2$
has upper tail at most $\e^{-av}$ at $v\ge0$, by the exponential
supermartingale. Choose $a$ larger than $4p+4$, then $\kap$
small. With $K$ the exponential of the positive part of this
supremum we obtain
\[
 \log(P/P_0)\le\log K+\epsilon s-3\int_0^s U^2/P\dd s'.
\]
This bounds the time integral for $r$ and, since $P\ge1$,
the positive term in the log derivative. Increasing $K$ by
a fixed factor proves \eqref{revbounds}.
\end{proof}

For $z=x+iy$ write $H_t(z)=f(F_t(z))|F_t'(z)|^d$. If the test
is supported in heights at most $b_1$, univalence and the
pre-Schwarzian bound $|F_t''/F_t'|\le C/y$ give
\begin{equation}\label{Hbound}
 |\partial_x H_t|\le C\|f\|_{C^1}
       \one_{\{Y_t\le b_1\}}\big(|F_t'|^{d+1}+y^{-1}|F_t'|^d\big).
\end{equation}
The same bound covers $|H_t|/y$. We record the domination
explicitly. For $0<y\le b_1$, $u=x/y$, the $L^2$ norm of the
right side of \eqref{Hbound} is bounded by
\begin{equation}\label{dom}
 C_{b_1}\|f\|_{C^1}(1+u^2)^C(1+y^{-1})
 \begin{cases}
      (1+t/y^2)^{-1/3},&0<t\le1,\\
      t^{-1}(1+y^{-1/10})(1+t/y^2)^{-1/3},&t>1 .
 \end{cases}
\end{equation}
Indeed $1+t/y^2\le 2K P_0\e^{(2+\epsilon)s}$ and
$(1-\epsilon)/(2+\epsilon)>1/3$. On $Y_t\le b_1$ one also
has $t\le C_{b_1}K P_0 y^{-\epsilon}$. Take a fixed sufficiently
high moment in Lemma~\ref{reverse}, for example $p=40$.
For $y>b_1$ the terms vanish. Multiplying by $y^{d-1}$ and
integrating in $y$ gives $C(1+|\log t|)$ for $t\le1$, by splitting
at $\sqrt t$, and $Ct^{-1}$ for $t>1$, apart from the displayed
test and $u$ factors. Both bounds are square integrable in time.

\subsection{Identifying the Stochastic Integral}
\begin{lemma}[Marking Before the Visit]\label{dual}
For $f\in C_c^2(\HH)$ we have
\begin{equation}\label{mart}
 N_\eta(f)-\E N_\eta(f)
   =\gamma\int_0^\infty R_{\kap,f}(t)\dd B_t,\qquad
 R_{\kap,f}(t)=\int_\HH G(w)\partial_x H_t(w)\dd^2w .
\end{equation}
\end{lemma}
\begin{proof}
The coefficient in \eqref{mart} belongs to $L^2(\dd t\,\dd\PP)$
by \eqref{mass} and \eqref{dom}, using Minkowski's inequality.
We justify the identification with the terminal content, where
pointwise Green martingales need not be uniformly integrable.

Mark the path by $N_\eta(\dd z)$ and disintegrate over
$G(z)\dd^2z$. Write $\PP^z$ for the path law of the marked curve
and $\tau$ for the time it visits $z$. For almost every $z$, on
the past at any rational $t$, the law with $\tau>t$ has density
$G_t(z)/G(z)$ relative to chordal SLE, by \eqref{G}. A single
exceptional set suffices, using countable generating classes.
Until the visit, It\^o's formula gives
\[
   \dd G_t(z)=-\gamma |g_t'(z)|^{2-d}G_x(Z_t(z))\dd B_t.
\]
For the drift, direct differentiation gives
$(\kap/2)G_{xx}+2\Re(1/w)G_x+2\Im(1/w)G_y
 -2(2-d)\Re(1/w^2)G=0$.

For detail on stopping, exhaust the state
$(Z_t(z),|g_t'(z)|)$ by compact boxes inside
$\HH\times(0,\infty)$, stopping at exit or a fixed terminal time
$T$. At exit before $T$ the marked point is still unvisited.
The stopped density identity follows by rounding the exit up to
rational mesh times, retaining only paths still inside a larger
box up to that rounded time. For each path continuous up to the
exit this extra restriction eventually disappears. On the
unmarked side the density in the larger box is bounded. Use
bounded convergence, initially for rational $T$. The exit times
increase to $\tau\wedge T$ under $\PP^z$, since the curve is
simple and the imaginary part tends to zero upon visiting $z$.
On the unmarked side a fixed interior point is almost surely
missed. This also follows for a.e.\ $z$ by zero planar area.

Let $Y_t=\int_0^{t\wedge T} H_s^*\dd B_s$ be the conditional
expectation martingale of a centered real or imaginary part of
$\exp(i\int_0^T h\dd B)$ for deterministic step functions $h$.
Use the explicit Gaussian version obtained by multiplying
$\exp(i\int_0^{t\wedge T}h\dd B)$ by
$\exp(-\int_{t\wedge T}^T h^2\dd r/2)$ before taking the part
and centering. This version is a bounded continuous path functional
also on the marked paths, and $H^*$ is bounded.
Applying the product formula
to the stopped density and $Y$ and then removing the stops gives
\begin{align*}
 \int f(z)G(z)\E^z Y_{\tau\wedge T}\dd^2z
  =-\gamma\,\E\int_0^T H_t^*
    \int f(z)|g_t'(z)|^{2-d}G_x(Z_t(z))\dd^2z\dd t .
\end{align*}
The absolute integrability on the right follows
from $|G_x(w)|\le C_\kap G(w)/\Im w$, the substitution $z=F_t(w)$,
and the $|H_t|/y$ estimate after \eqref{Hbound}.
On the left, the expression is $\E[Y_T N_\eta(f)]$.
Indeed the mass accumulated up to time $t$ is adapted and
continuous by \cite[(3.1)]{ps}. Approximate its Stieltjes integral
by right endpoints, project $Y_T$ there and pass to the limit
by boundedness and the finite mean mass. The mass after $T$
carries the factor $Y_T$.

Change variables on the right and integrate by parts in $x$.
For each $y>0$ the transformed test is zero at large $|x|$.
The two absolute integrability bounds justify this operation
after time integration. We obtain
$\gamma\E\int_0^T H_t^* R_{\kap,f}(t)\dd t$.
This duality identifies the terminal random variable even if
one starts only with its first moment. The resulting characteristic functions
determine the signed measures on all Brownian cylinders.
The content is measurable in the driving Brownian motion, proving
\eqref{mart}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{chord}]
For fixed $t,y>0$ and $x\to0$, as $\kap\to0$ we have
$F_t(w)\to F_t^0(w)=\sqrt{w^2-4t}$ locally uniformly on $\HH$
with derivatives, using the branch in $\HH$. This follows
from the reverse equation on interior compact sets and Cauchy's
formula. At $w=iy$, put $v=\sqrt{y^2+4t}$. The derivative of
$F_t^0$ there is $y/v$, and the horizontal derivative of its
modulus vanishes. Thus $\partial_x H_t(iy)$ in the limit is
$(y/v)^2\partial_x f(iv)$.

Use $x=yu$ and couple the normalized measures proportional to
$p_\kap(u)\dd u$ so that $u\to0$ almost surely, independently
of the driving motion. The moment bounds \eqref{mass} and
\eqref{revbounds} give uniform integrability of the squared
integrands for fixed $y,t$ (use the same estimate with a higher
moment). Hence convergence holds in $L^2$ there. The integrated
bound \eqref{dom} gives convergence of the coefficient in
$L^2(\dd t\,\dd\PP)$, first integrating in $y$ and then in time.
Changing from $y$ to $v$ gives exactly \eqref{R}.
It\^o isometry, \eqref{mart} and \eqref{expect} finish the proof.
\end{proof}

\begin{lemma}[Tests on Several Annuli]\label{series}
Use a smooth partition of unity in $\log|w|$ by translates
$\chi(\log|w|-j)$, $j\in\Z$, with $\chi$ supported in $(-1,1)$.
Write $f_j$ for the pieces of a test supported in a fixed angular
sector compactly inside $\HH$. Put $r_j=\e^j$ and
$M_j=\|f_j(r_j\,\cdot)\|_{C^2}$. Then
\begin{align}
 \|N_\eta(f_j)-\E N_\eta(f_j)\|_2&\le C\gamma r_j^d M_j,\nonumber\\
 \left|\E N_\eta(f_j)-\int f_j(iy)\dd y\right|
           &\le C\kap(1+|j|)(r_j^d+r_j)M_j .\label{annuli}
\end{align}
Consequently \eqref{clt} holds for varying tests converging in
$C^2$ on compact sets, with limiting kernel \eqref{R} for the
limiting test, if $(1+|j|)(r_j^d+r_j)M_j$ has a summable majorant
independent of $\kap$. For tests chosen independently of the
chord, compact convergence in probability and a majorant bounded
by a tight factor suffice for convergence in probability of the
error in \eqref{clt}.
\end{lemma}
\begin{proof}
Scale to the unit annulus. The content scales by $r_j^d$ and
axis length by $r_j$, with
$|r_j^d-r_j|\le\kap |j|(r_j^d+r_j)/8$. This proves
\eqref{annuli}. For finitely many terms use Theorem~\ref{chord}
and the bounds on differences. The remaining tails are uniformly
small by the triangle inequality, also for the limiting stochastic
integral by isometry. For random tests condition first, restricting
the tight factor to a fixed large bound. The same argument
applies to the difference from a limiting random test independent
of the Brownian motion. Convergence of the full error is asserted
on that coupling.
\end{proof}

\section{The Length Unit Under a Content Mark}\label{unit}
Here are the local inputs from \cite{circle} used in
Theorem~\ref{disp}. We state them explicitly as hypotheses from
that manuscript.
\begin{enumerate}[label=(\roman*)]
\item By Proposition 5 there, on hitting a fixed open disk centered
at zero, $\nroot_\kap$ converges as a finite measure to
$(4\pi)^{-1}\dd\theta\dd s$ on the lines meeting the disk.
The boundary has zero limiting mass.
\item By Lemma 8 there, for every $\beta<1$ the first bound of
\eqref{good}, with a sufficiently large fixed constant, fails
on a set of mass tending to zero on this restriction.
The pair $(\eta,Q_\eta)$ approaches the graph of round arclength
on the compact family of limiting lines in measure.
The measure topology is weak convergence on the sphere.
\item Use the ambient and intrinsic identification (4.1) in
\cite{circle}, with the semicircle length convention
$\epsilon^{\kap/4}\exp(\gamma X_{\rm chart,\epsilon}/2)\dd x$ in
a flat boundary chart. In particular
$N_\eta=c_\kap M_\eta$ for ordinary Euclidean tube content $M_\eta$,
and $c_\kap\to1/2$ by Theorem 3 there.
\end{enumerate}
The rate in (iii) is immaterial to the marking calculation. The
calibration for testing the length itself is a separate matter.

In the normalization of \cite[(4.4)]{zhan}, for $p\in\C$,
\begin{equation}\label{palm}
 \nroot_\kap(\dd\eta)N_\eta(\dd p)
       =c_\kap\,\pr_\kap^{p}(\dd\eta)\dd^2p .
\end{equation}
After starting at $p$, this is a two-sided whole-plane SLE
through infinity. Let $\eta^+$ be the outgoing arm and
$\eta^-$ the reversal of the incoming arm, both from $p$ to
infinity. By reversibility and resampling in \cite[\S2.2]{zhan}
each has the whole-plane $\mathrm{SLE}_\kap(2)$ law and,
conditionally on either, the other is chordal SLE in its complement.

\begin{lemma}[Calibration in a Slit]\label{cal}
Let $\psi:\HH\to\C\setminus\eta^+$ take $0,\infty$ to
$p,\infty$. Conditionally on $\eta^+$ write
$\eta^-=\psi(\xi)$ for a standard chordal SLE $\xi$ independent
of $\eta^+$. Then the flat measure on the second arm is
\begin{equation}\label{slitunit}
             N_\eta|_{\eta^-}=\e^{\kap c_0/8}\psi_*(|\psi'|^d\,b_\kap m_\xi),
               \qquad c_0=\log2-1/2 .
\end{equation}
The same assertion holds with the arms interchanged.
\end{lemma}
\begin{proof}
We detail the local comparison since an unspecified multiplicative
error of order $\gamma$ would shift the answer. In the plane a
field $X^{\rm pl}$ includes its metric background. The ambient
length in input (iii) can be compared with the local limit
\begin{equation}\label{planechaos}
 \epsilon^{\kap/8}\e^{\gamma X^{\rm pl}_\epsilon(w)/2}N_\eta(\dd w),
 \qquad X^{\rm pl}=X+\tfrac{\mathsf Q}2\log g,\qquad
               \mathsf Q=2/\gamma+\gamma/2 .
\end{equation}
More precisely, the displayed plane limit is $\e^{\kap c_0/8}$ times the round Wick length, since
$\var X_\epsilon(w)=\log(1/\epsilon)-\tfrac12\log g(w)+c_0+o(1)$,
$c_0=\log2-1/2$. We account for this deterministic factor below.
Pulling a plane field through a conformal map adds
$\mathsf Q\log|\psi'|$. For the interior chaos in
\eqref{planechaos} the resulting power on the reference measure
is $\gamma\mathsf Q/2-\kap/8=d$. This follows by replacing a
mapped circle by a circle of radius $\epsilon|\psi'|$.
On compact interior sets the two Wick approximations agree in
$L^2$ by the mixed logarithmic covariance bound and finite
$\kap/4$-energy of content, as in \cite[\S4.1]{circle}.
The finite-energy assertion holds on the marked law by
\eqref{palm}. We work on open subarcs away from the two ends.

To make the constant precise, keep the round field $X$ and
compare on a relatively compact disk in $\HH$ meeting the
subarc. Pull back $X+(\mathsf Q/2)\log g$ by $\psi$ with the
background shift. This field and an independent free boundary
GFF $\Gamma$ on $\HH$ can be coupled to differ by a continuous
function on smaller disks. Indeed, condition on the slit map,
use the common zero boundary GFF in the disk in the domain Markov
decomposition, and absorb the harmonic remainders and pinning
constants into the difference. Both fields have the same
coefficient of the interior logarithm. The chord remains
independent. A continuous shift multiplies both lengths by
the same continuous factor, even for a random difference in
this coupling. One can localize on countably many interior
disks and exhaust the subarcs.

For $\Gamma$ the quantum length on each side of the chord is
exactly $b_\kap$ times the interior chaos in the convention of
\eqref{planechaos} with base $m_\xi$, by
\cite[Theorem 1.2, (1.3)--(1.4)]{ps}. To see that this compares
the same boundary coordinates, restrict to a compact subarc before a rational time $T$ and away from the initial
point. The finite-slit chart and the chart of the completed
side of the loop agree up to a conformal change near that boundary
interval. Indeed they parametrize the same side locally, and their
transition extends across the real interval by prime-end
continuity and reflection, with positive derivative. The changes
can depend on the path. In the finite-slit chart the transformed
field is a free boundary GFF plus a function continuous near
each such interval, by \cite[Theorem 2.8]{ps}. The logarithmic
terms at zero and the continuous inverse chart away from zero
give continuous corrections there. Apply the simultaneous boundary
coordinate rule of \cite[Theorem 4.3]{sw} on smaller half disks
with rational centers and radii, using the free and harmonic
decomposition on their diameters. Here one takes a countable collection of small deterministic
half disks in the finite-slit coordinate, covering the open
real intervals. Whenever the inverse transition is defined on
the closure of such a half disk, the inverse image is bounded
and the distinguished diameter pulls back to a straight segment
with positive derivative. The almost sure simultaneous assertion
on these countably many disks suffices.
This proves the comparison also in the random chart.
The semicircle renormalization has no additional constant.

Write $\widetilde N=|\psi'|^{-d}(\psi^{-1})_*N_\eta$ on
the open chord, where the derivative is evaluated in $\HH$.
Let $\mu_Y[\nu]$ denote the plane power chaos of
\eqref{planechaos} with field $Y$ and reference measure $\nu$.
For the transformed round field $Y$ just used we have shown
\[
      \e^{-\kap c_0/8}\mu_Y[\widetilde N]
                   = b_\kap\mu_Y[m_\xi] .
\]
Remove the continuous difference $Y-\Gamma$ in each smaller
disk. Taking expectation over $\Gamma$ given the curves multiplies
both reference measures by the same strictly positive continuous
variance factor. Indeed the two local chaoses are $L^2$ limits
at small $\kap$ by the content energy bound and by
\cite[Section 3.3]{ps}, respectively. This proves
\eqref{slitunit} by exhaustion. The endpoints have no mass.
\end{proof}

Only $1+O(\kap)$ precision in this factor will be used. In
particular no asymptotic expansion of the ratio of Euclidean
to conformal Minkowski content is required.

\section{A Whole-Plane Arm on Many Scales}\label{arm}
In this section take $p=0$. Parametrize a whole-plane arm
$\alpha$ by logarithmic capacity $t\in\R$. Its exterior map
$g_t$ has derivative $\e^{-t}$ at infinity in the leading
coefficient convention. Write $\lambda(t)$ for a continuous
driving angle, $\Theta=\lambda(0)$ modulo $2\pi$, and
$L_\gamma=\log(1/\gamma)$. The angle $\Theta$ is uniform and
independent of the rotated arm by rotation invariance.

\begin{lemma}[Angular Control]\label{armbound}
Fix any $M<\infty$. With probability tending to one, all points of
the arm with $|\log|w||\le M L_\gamma$ lie on a single continuous
lift of its argument satisfying
\begin{equation}\label{armangle}
       |\arg w-\Theta|\le C_\gamma\gamma(1+|\log|w||)^2,
                       \qquad C_\gamma=\tight(1).
\end{equation}
The same holds separately for the two arms under $\pr_\kap^0$.
Their two driving directions at time zero differ by
$\pi+o_{\PP}(1)$ modulo $2\pi$.
\end{lemma}

\begin{proof}
\lead{The driving angle.}
The stationary gap $X$ has density proportional to
$\sin(x/2)^{8/\kap}$ on $(0,2\pi)$, and
$\dd\lambda=\gamma\dd B+\cot(X/2)\dd t$,
$\dd X=\gamma\dd B+2\cot(X/2)\dd t$,
in the increment convention of \cite[(3.2)--(3.6)]{zhan}.
Stationarity follows from scale invariance and the density
from zero flux. Integrating the density gives
$\E\cot^2(X/2)=\kap/(8-\kap)$. Thus on every unit interval
the expected oscillation of $\lambda$ is at most $C\gamma$
by the Brownian maximum bound. Summing the unit oscillations
with weights $(1+|j|)^{-2}$, $j\in\Z$, gives a tight random
variable $K_\gamma$ with
\begin{equation}\label{drive}
   |\lambda(t)-\lambda(0)|\le K_\gamma\gamma(1+|t|)^2
                                  \qquad(t\in\R).
\end{equation}

\lead{An escape estimate.}
At any deterministic time $j$, invert the exterior coordinate.
The future of the arm is radial $\mathrm{SLE}_\kap(2)$ to zero
with the force point at the image of the starting point, by
\cite[\S2.2]{zhan}. Its radial time is $t-j$ by the derivative
at infinity. We claim that for a fixed $D>1$ and $c>0$,
\begin{equation}\label{exit}
 \PP\{\exists t\ge j+D:\ |g_j(\alpha(t))|\le 12\}
                                    \le C\e^{-c/\kap}.
\end{equation}
Here are details of uniformity in $\kap$. Relative to ordinary
radial SLE with initial gap $x$, the force-two density at horizon
$u$ is at most $\e^{u/4}\sin(x/2)^{-2/\kap}$.
Indeed under ordinary radial SLE the gap drift is $\cot(X/2)$.
For $f(x)=\sin(x/2)^{2/\kap}$,
$\kap f'/f=\cot(x/2)$ and its generator divided by $f$ is
$-1/4+(3/(2\kap)-1/4)\cot^2(x/2)$. The stochastic exponential
is the ratio $f(X_u)/f(x)$ times the exponential of minus the
integrated generator ratio. Localization at the endpoints
is removed by the divergent scale integrals for both diffusions
for small $\kap$. The average of the initial factor is bounded
by the ratio of the sine integrals with powers $6/\kap$ and
$8/\kap$.

Choose an integer $n$ with $\e^{-n}<1/12$.
By time $m$ the ordinary radial trace has reached radius
$\e^{-m}$ or smaller, since distance from zero to the boundary
is at most the conformal radius. The radial estimate in the proof
of \cite[Theorem 4.6, p.\ 37]{ap} bounds the probability of
returning to radius $\e^{-n}$ afterwards by
\[
          C\exp\{(C_0-(8-\kap)(m-n)/2)/\kap\},\qquad m>n .
\]
Apply the preceding density bound at $m+1$ for the return
during $[m,m+1]$ and sum over $m\ge D$, taking the integer
$D$ sufficiently large. This proves \eqref{exit}.

The exterior inverse satisfies
$|g_j^{-1}(w)-\e^j w|\le5\e^j$ for $|w|\ge1$.
Indeed the initial arc lies in the disk of radius $4\e^j$
by Koebe applied after inversion. Use the maximum principle
on the analytic difference, including infinity. By a union
bound we can exclude all returns in \eqref{exit} at all integer
$j$ with $|j|\le (M+2)L_\gamma+2D$.
If $|\log|\alpha(t)||\le M L_\gamma$, then $t$ is in this
enlarged interval up to a fixed additive constant. The lower
bound follows from Koebe and the upper bound follows by applying
the escape estimate at $j=\lceil M L_\gamma\rceil$.
Using $j=\lfloor t-D\rfloor$ now gives
\begin{equation}\label{radcomp}
       7\e^{t-D-1}\le|\alpha(t)|\le4\e^t .
\end{equation}

\lead{Passing to the trace.}
For each such $t$ put
$u(r)+i v(r)=\log g_{t-r}(\alpha(t))$, $r>0$, with
the lift chosen from the tip. More precisely, begin at
$g_t^{-1}(\e^{\delta+i\lambda(t)})$ for $\delta>0$ and let
$\delta$ decrease to zero. By continuity of $g_t^{-1}$ at the
tip preimage this gives the desired point at every $r>0$.
The angular trapping argument below starts at positive height,
where its initial angle is exactly $\lambda(t)$, and passes to
the limit. Thus it does not require a uniform tip derivative. The exterior
equation gives
\begin{equation}\label{angular}
 u'=\frac{\sinh u}{\cosh u-\cos(v-\lambda(t-r))},
 \qquad
 v'=\frac{-\sin(v-\lambda(t-r))}
              {\cosh u-\cos(v-\lambda(t-r))}.
\end{equation}
For $0\le r\le D+1$ the angle stays between the extreme driving
angles on this interval whenever their oscillation is less than
$\pi$. This follows at the endpoints of that interval of angles
from the sign of $v'$. By \eqref{drive} this condition holds simultaneously
on the enlarged time range with probability tending to one.
At $r=t-\lfloor t-D\rfloor$ we have $u\ge\log12$.
Since $u'\ge\tanh(u/2)$, at $r\ge D+1$ the reciprocal
denominator in \eqref{angular} is bounded by $C_D\e^{-r/2}$.
Use $|\sin(v-\lambda)|\le |v-\lambda(0)|+|\lambda-\lambda(0)|$,
\eqref{drive}, and Gronwall's inequality. This gives
\[
 \sup_{r\ge0}|v(r)-\lambda(0)|
             \le C_D K_\gamma\gamma(1+|t|)^2 .
\]
As $r\to\infty$, $\e^{t-r}g_{t-r}(\alpha(t))\to\alpha(t)$
by the same exterior map bound. The estimate holds throughout
$[-M L_\gamma-\log4,\lceil M L_\gamma\rceil+D]$ by the same
choice $j=\lfloor t-D\rfloor$ in the escape bound.
This interval contains all visits to the band and the angular
error is uniformly $o_{\PP}(1)$ on it. It thus picks a common
lift there. Equation \eqref{radcomp}
proves \eqref{armangle}.

Finally the two arms converge jointly to opposite rays up to
rotation. For completeness, stop the first one at capacity
$r_0$ in length units. In the inverted exterior disk the two
remaining arms to the center each have the radial law just used.
The stationary gap tends to $\pi$. On any fixed horizon the
ordinary radial LDP \cite[Theorem 1.2]{ap} forces convergence to
a radius, and the averaged density bound transfers this to both
arms. The return argument with arbitrary fixed $n$ controls the
tails. Inverting back, the exterior inverse differs from scaling
by at most $5r_0$, and the discarded initial arc lies in
$|w|\le4r_0$. Send $r_0$ to zero. Comparing with \eqref{armangle}
on the unit circle gives the last assertion. No independence of
these two radial arms is used.
\end{proof}

\section{The Slit Domain in Logarithmic Coordinates}\label{strip}
We need derivative bounds inside a slit domain. There is no
claim about derivatives at individual boundary points.
Write $E=\e^{i\Theta}$ for the first direction in
Lemma~\ref{armbound}, put the mark at zero, and rotate by $E^{-1}$.
For $S=\{\zeta:0<\Im\zeta<\pi\}$ choose the slit map $\psi$
in these rotated coordinates so
\[
       P(\zeta)=\log\psi(\e^\zeta):S\longrightarrow\Omega .
\]
The domain $\Omega$ lies between a lift of the first arm and
its translate by $2\pi i$. The lift is oriented towards larger
real parts at its positive end. The branch is chosen so the middle
contains $i\pi$. Normalize the inverse $q=P^{-1}$ by
$\Re q(i\pi)=0$. All assertions about this choice are on the
events where it is possible. An arbitrary measurable normalization
depending on the slit alone can be used otherwise.

\begin{lemma}[Interior Estimates in the Strip]\label{chart}
Fix $M>0$. With probability tending to one, on
$|\Re w|\le (M+2)L_\gamma$, $\pi/4\le\Im w\le7\pi/4$,
\begin{align}
 |q(w)-w/2|&\le C_\gamma\gamma(1+|\Re w|)^3,\nonumber\\
 |q'(w)-1/2|+\sum_{j=2}^4|q^{(j)}(w)|
           &\le C_\gamma\gamma(1+|\Re w|)^2 .\label{logq}
\end{align}
Here and below $C_\gamma$ denotes tight factors, which may
change from one bound to the next. The analogous estimates
hold for $P(\zeta)-2\zeta$ with $|2\Re\zeta|\le (M+1)L_\gamma$
and $\pi/4\le\Im\zeta\le3\pi/4$.
In particular the image of the vertical ray $\e^{x+i\pi/2}$
in the half-plane can be parametrized on the physical band
$|\log r|\le M L_\gamma$ by
\begin{equation}\label{axis}
 -r\e^{i\gamma a_\gamma(\log r)},\qquad
    |a_\gamma^{(j)}(s)|\le C_\gamma(1+|s|)^2,\quad 0\le j\le2 .
\end{equation}
For both slit choices the other arm on this band has a preimage
in $|\arg w-\pi/2|<\pi/8$ in $\HH$ with probability tending to one.
\end{lemma}
\begin{proof}
Lift the slit along its continuous parametrization. It is a
proper simple line from left to right, and its translates are
disjoint because the original arm is simple. The covering map
identifies the region between consecutive lifts with the slit
complement. In a much larger slab $|\Re w|\le M' L_\gamma$,
\eqref{armangle} controls all visits of one lift by
$C_\gamma\gamma(1+|\Re w|)^2$ in absolute imaginary part.
The translate satisfies the same bound about $2\pi$. The
middle rectangle between these error bands is in $\Omega$.
Indeed each proper lift separates the high and low parts of
the slab along any vertical crosscut extending beyond both
error bands for that lift. Equivalently, its signed crossing
number of a vertical line across the slab is one from left
to right. This argument only uses the component between the
two consecutive lifts, and permits backtracking. In the slab the
portion of this component adjoining the middle rectangle is
bounded in height between $-1$ and $2\pi+1$ for small $\gamma$.
To see this directly, the initial and final pieces outside the
slab lie to its left and right after taking the intervening time
interval in the proof of Lemma~\ref{armbound}. A point of the
central slab above the entire intervening upper lift or below
the entire intervening lower lift can be joined vertically to
the corresponding end at infinite height on its vertical line.
The side is determined by deforming the intervening lift to
a horizontal crossing there, keeping the point and the outside
pieces fixed. This gives the claimed inclusion.

The imaginary part of $q$ is in $(0,\pi)$ with boundary data
zero on the lower lift and $\pi$ on the upper one, by boundary
correspondence and orientation. Thus
$V(w)=\Im(q(w)-w/2)$ is harmonic, bounded on the slab and on
the two lifts satisfies
$|V(w)|\le C_\gamma\gamma(1+|\Re w|)^2$. For an interior point
with real coordinate $s$, harmonic measure of boundary at
horizontal distance at least $j$ is at most $C\e^{-c j}$
up to the vertical ends. For example use the barrier
\[
     C\frac{\cosh(c(\Re w-s))}{\cosh(cj)}
                        \cos(c(\Im w-\pi))
\]
on the part within distance $j$, with $c>0$ so small that
the cosine is bounded below there. The maximum principle
gives the estimate also on an irregular side. Sum over unit
intervals and take $M'$ so large that the end contribution
is $O(\gamma^2)$ on $|s|\le (M+3)L_\gamma$. This proves
$|V|\le C_\gamma\gamma(1+|s|)^2$ on the middle region.
Interior harmonic estimates and the Cauchy--Riemann equations
give \eqref{logq}, integrating along the middle from $i\pi$
for the real part. The proof works on any fixed smaller interior
height band.

On circles of small fixed radius about $2\zeta$ the error in
$q(w)-w/2$ tends uniformly to zero. Rouch\'e's theorem and
differentiation of the inverse give the estimates for $P$.
Its imaginary error has the sharper quadratic bound from $V$.
The real coordinate along the middle has derivative $2+o(1)$.
Solving for this coordinate gives \eqref{axis}, including the
derivative estimates. Finally the other arm has angles
$\pi+o_{\PP}(1)$ uniformly in the physical band, by
Lemma~\ref{armbound}. Use \eqref{logq} and then interchange arms.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.92cm,y=.82cm,>=Latex]
 \fill[sea!5] (-.05,0) rectangle (5,2.6);
 \draw[thick,ink,->] (0,0)--(5,0);
 \draw[thick,ink,->] (0,2.6)--(5,2.6);
 \draw[thick,brick,dashed,->] (0,1.3)--(5,1.3);
 \node[below,ink,font=\small] at (2.5,-.12) {$S$};
 \node[above,ink,font=\small] at (2.5,2.63) {$\Im\zeta=\pi$};
 \draw[->,thick,ink] (5.45,1.3)--node[above] {$P$}(6.85,1.3);
 \begin{scope}[shift={(7.3,0)}]
 \fill[sea!5] (0,.12) ..controls(1,.45) and(2,-.32)..(3,.02)
     ..controls(4,.34) and(4.5,-.07)..(5,.05)--(5,2.65)
     ..controls(4.5,2.53) and(4,2.94)..(3,2.62)
     ..controls(2,2.28) and(1,3.05)..(0,2.72)--cycle;
 \foreach \y in {0,2.6}{
 \draw[thick,ink,->,shift={(0,\y)}] (0,.12)
  ..controls(1,.45) and(2,-.32)..(3,.02)
  ..controls(4,.34) and(4.5,-.07)..(5,.05);}
 \draw[thick,brick,dashed,->] (0,1.4)..controls(1.8,1.39) and(2,1.17)..(3,1.28)
     ..controls(3.7,1.37) and(4.2,1.35)..(5,1.35);
 \node[below,ink,font=\small] at (2.5,-.12) {$\Omega$};
 \node[above,ink,font=\small] at (2.5,2.7) {translated lift};
 \end{scope}
\end{tikzpicture}
\caption{The center of the strip maps to the dashed curve in
\eqref{axis}. The two boundary lifts differ by $2\pi i$.
The vertical scales differ in the two schematic panels.}
\end{figure}

\section{First Variations of the Two Arms}\label{sum}
Work under the two-arm law and use coordinates in which the
marked point is zero and the first driving direction is $1$.
We always rotate the entire pair together. A chord conditional
on the first arm can be driven by a fresh Brownian motion
independent of that arm and its direction. For resampling the
first arm below, radial tests are taken before the random rotation.

Put $s=\log r$. Use a smooth cutoff $\chi_\gamma(s)$ equal to
one on $|s|\le M L_\gamma-1$, vanishing for $|s|\ge M L_\gamma$,
with uniformly bounded derivatives. Choose $M$ so large that
\begin{equation}\label{M}
  M\min(1,b,\beta-a_\infty)>3,\qquad M\beta>3.
\end{equation}
Denote the flat measures of the two arms, restricted by
$\chi_\gamma(\log|w|)$, by $N_\pm^\circ$. For this section
use smooth functions $W$ on the entire plane satisfying
\begin{equation}\label{testdecay}
  |\nabla^j W(w)|\le C_W(1+|w|)^{-1-b-j},\quad 0\le j\le 3 .
\end{equation}
Functions of the actual radius below can just be smooth on
$[0,\infty)$ with the corresponding bounds there.

\begin{lemma}[The Arm in the Slit]\label{minus}
For a test as in \eqref{testdecay}, let $W_y$ denote its derivative
in the imaginary direction, and write
\begin{equation}\label{noise}
    Z(W)=2\int_0^\infty
          \left(\int_{4t}^\infty\sqrt{r-4t}\, W_y(-r)\dd r\right)
                                                        \dd B_t ,
\end{equation}
where $B$ drives the conditional chord. For $a_\gamma$ in
\eqref{axis}, one has
\begin{align}
 \frac{N_-^\circ(W)-\int_0^\infty W(-r)\dd r}{\gamma}
   = Z(W)-\int_0^\infty
      \chi_\gamma(\log r)\,r a_\gamma(\log r) W_y(-r)\dd r
      +o_{\PP}(1).\label{minusformula}
\end{align}
The estimate is uniform in probability on compact one-parameter
families with the same bounds on the first parameter derivative.
It also holds for a radial test $W(w)=w_0(|w|)$ as specified
above, in which case both leading terms on the right vanish.
\end{lemma}
\begin{proof}
Choose smooth cutoffs in $\HH$ equal to one for
$|\arg w-\pi/2|\le\pi/8$, $|2\log|w||\le M L_\gamma+1$,
and vanishing for $|\arg w-\pi/2|\ge\pi/4$ or
$|2\log|w||\ge (M+1)L_\gamma$. Use bounded derivatives in
the logarithmic variables. Denote the product by $\tau_\gamma$.
By Lemma~\ref{chart}, with probability tending to one the
integral on the second arm equals $N_\xi(f_\gamma)$ for the
independent chord, where
\[
 f_\gamma(w)=\e^{\kap c_0/8}\tau_\gamma(w)
   \chi_\gamma(\log|\psi(w)|)\,W(\psi(w))|\psi'(w)|^d .
\]
The measure $N_\xi$ here uses \eqref{norm}. The cutoffs on the
preimage do not change the integral on this event. For fixed
$M$ the errors in \eqref{logq} are $o_{\PP}(1)$ throughout
the enlarged band. On its good slit event $|\psi(w)|\asymp |w|^2$
and $|\psi'(w)|\asymp |w|$ on the support. Derivatives through
order three in logarithmic variables of $\psi$ are $O(|w|^2)$
there. The same estimates hold with fixed constants by discarding
a slit event of vanishing probability. We may set the test to
zero on that exceptional slit event, before drawing the chord.

On the $j$-th annulus of Lemma~\ref{series} we therefore have
\[
   M_j\le C C_W \e^{dj}(1+\e^{2j})^{-1-b}.
\]
For radial tests bounded derivatives in $r$ give the same
estimate since the annuli avoid zero. After multiplication by
the factor in that lemma the bound is summable uniformly once
$d-1<b/2$. On compact sets the limiting test is
$2|w|\,W(w^2)$ times the fixed angular cutoff. At $w=iv$ the
horizontal derivative of this test is $4v^2 W_y(-v^2)$.
Substituting $r=v^2$ in \eqref{R} gives \eqref{noise}.
The centered chord term, after division by $\gamma$, thus
differs from $Z(W)$ by $o_{\PP}(1)$.

It remains to integrate $f_\gamma$ on the imaginary axis.
By \eqref{logq} the additional factor
$\e^{\kap c_0/8}|\psi'|^{d-1}$ differs from one by
$O(\kap(1+|\log r|))$ on the support. Its integrated effect is
$O_{\PP}(\kap)$ by \eqref{testdecay}. The ordinary line element in
\eqref{axis} is
$\sqrt{1+\gamma^2(a_\gamma'(\log r))^2}\dd r$.
The extra factor contributes $O_{\PP}(\gamma^2)$ since all
fixed powers of $1+|\log r|$ are integrable against
$(1+r)^{-1-b}\dd r$. Taylor expansion of
$W(-r\e^{i\gamma a_\gamma})$ gives the second term in
\eqref{minusformula}, with an integrated remainder
$O_{\PP}(\gamma^2)$ by the same estimate. Removing the cutoff
from the zeroth-order term costs $o(\gamma)$ by \eqref{M}.
The computation is exact in the angular variable for a radial
test. For a parameter in a compact interval apply the same
bounds to its derivative, and bound the supremum of the
stochastic error by the error at one endpoint plus the integral
of the absolute derivative error. Conditional $L^2$ convergence
and domination on the good slit event justify this integration.
\end{proof}

\begin{lemma}[The Outgoing Arm]\label{plus}
For any radial test as in Lemma~\ref{minus},
\begin{equation}\label{rad}
    N_+^\circ(w_0(|\cdot|))=\int_0^\infty w_0(r)\dd r
                                           +o_{\PP}(\gamma).
\end{equation}
For any $W$ in \eqref{testdecay},
$N_+^\circ(W)=\int_0^\infty W(r)\dd r+\tight(\gamma)$.
Let $W_q(w)=\rho_0(q+w)$ where $\rho_0$ satisfies
\eqref{testdecay} in the same coordinates. For this family,
\begin{equation}\label{remoteplus}
 \lim_{R\to\infty}\limsup_{\gamma\downarrow0}
 \PP\left\{\sup_{R\le q\le2R}
  \frac{|N_+^\circ(W_q)-\int_0^\infty W_q(r)\dd r|}{\gamma}>
                         \epsilon\right\}=0\qquad(\epsilon>0).
\end{equation}
\end{lemma}
\begin{proof}
Resample the outgoing arm given the other arm and use the radial
case of Lemma~\ref{minus}. The test and the cutoff in \eqref{rad}
are invariant under the choice of direction of the conditioning
arm. In particular the estimate holds uniformly on compact
families $w_0(r)=W_q(r)$ by the last assertion of that lemma,
regardless of subsequent selection of the parameter.

For the angular change from $r$ to a point of the outgoing arm
at radius $r$, \eqref{armangle} gives an absolute error for
$W_q$, $q\ge1$, bounded by
\[
 C C_\gamma \gamma r(1+|\log r|)^2(1+q+r)^{-2-b}.
\]
This uses the comparability of $|q+r\e^{i\theta}|$ and $q+r$
throughout the short angular interval. For $W$ omit $q$ in
this bound. To bound the error integral, dominate the radial
factor without $C C_\gamma\gamma$ by
$C(1+q)^{-b/2}(1+r)^{-1-b/4}$, using the boundedness of
$r(1+|\log r|)^2$ for $0<r<1$. The radial integral of the
last power against $N_+^\circ$ is tight. Indeed it follows by
the annular estimates with exponent $b/4$ in place of $b$
(or by the radial proof before removal of the zeroth-order
cutoff). Equation \eqref{rad} applied on each fixed $[R,2R]$
now gives \eqref{remoteplus} in the stated order of limits.
\end{proof}

\begin{lemma}[Cancellation on the Incoming Arm]\label{cancel}
Suppose $\rho_0$ in Lemma~\ref{plus} satisfies
$k(u)=(\rho_0)_y(u)$ and \eqref{gdef}. Then
\begin{equation}\label{cancelestimate}
 \sup_{R\le q\le2R}
 \left|\int_0^\infty\chi_\gamma(\log r)\,
                   r a_\gamma(\log r)k(q-r)\dd r\right|
       \le C C_\gamma R^{-b}(1+\log R)^3,\qquad R\ge 2 .
\end{equation}
\end{lemma}
\begin{proof}
Extend $B_\gamma(r)=\chi_\gamma(\log r)r a_\gamma(\log r)$
by zero for $r\le0$. For $j=0,1,2$ its derivatives on $r>0$
are bounded by $C C_\gamma r^{1-j}(1+|\log r|)^2$.
After $u=q-r$, the cancellations replace $B_\gamma(q-u)$ by
\[
       B_\gamma(q-u)-B_\gamma(q)+u B_\gamma'(q).
\]
For $|u|\le q/2$ its absolute value is at most
$C C_\gamma(1+\log q)^2u^2/q$. Since
$|k(u)|\le C(1+|u|)^{-2-b}$, this part costs at most
$C C_\gamma q^{-b}(1+\log q)^3$, including $b=1$.
For $|u|>q/2$ bound the three terms directly by
$C C_\gamma(1+|u|)(1+\log(1+|u|))^2$ and integrate.
\end{proof}

\section{Sending the Mark to Infinity}\label{far}
We return to the sampling in \eqref{sampling}.
It is important that a distant mark is chosen by a normalized
test of length. A loop conditioned to pass through a prescribed
point with no compensating average would give a different
experiment.

\subsection{Removing the Length Bias}
Let $G_\gamma(\eta)$ denote the bounded weight multiplying
$\nroot_\kap$ in \eqref{sampling}, before normalization, and
$Z_\gamma$ its mass. For a line $L'$ in $\ol U$ let $z_*(L')$
solve $T_{z_*}L'=L$ and let $G_0(L')$ be the limiting weight
computed with ordinary length on $L'$. Extend it by zero off
$\ol U$. It vanishes in a relative neighborhood of the boundary,
since the inverse images with $z\in\supp\omega$ are interior
to $U$. Denote by $\lambda_0(\dd L')=\dd\theta\dd s/(4\pi)$
the unnormalized line measure.

The local inputs (i)--(iii) of Section~\ref{unit} give
\begin{equation}\label{normalizer}
 Z_\gamma\longrightarrow Z_0=\int G_0\dd\lambda_0
                         =\frac{l_0}{4\pi\sqrt{\det H}}>0 .
\end{equation}
Indeed the first two derivatives in $z$ of the integrand in
\eqref{motion}, expressed relative to $Q_\eta$, converge off
the root with the measures on the arclength graph. Near the
root they are bounded by $C r^{-a_\infty}$ in round radius
$r$, since the motion fixes infinity and its parameter
derivatives there vanish at least linearly. By \eqref{good}
the omitted ball costs $O(r^{\beta-a_\infty})$ by summing
dyadic shells. This proves $C^2$ convergence by compactness of
the parameter ball. Take $c,C$ with strict margins for all
limiting lines and the ball constant large enough for (ii).
Minimizers and Hessians then converge wherever the limiting
weight can be nonzero. All loops in $U$ hit one fixed disk
by taking the neighborhood small. Bounded convergence along the
limiting graph applies. To evaluate the integral, the inverse
image $T_z^{-1}L$ has angle and offset
$(\theta_0-z_1,s_0-z_2\cos z_1)$ with Jacobian $\cos z_1$.
At that base line the square root of the motion Hessian
determinant of the log length is
$\cos z_1\sqrt{\det H}/l_0$, by stationarity. These two factors
cancel in the integral.

We also need the graph and ball control after marking a point
in a fixed compact set. Here is a useful consequence of the
absolute normalization (iii). For nonnegative compactly
supported continuous $f$,
\begin{align}
 \int N_\eta(f)\nroot_\kap(\dd\eta)
       &=c_\kap\int f(p)\dd^2 p
        \longrightarrow \tfrac12\int f(p)\dd^2p
        =\int\!\int_{L'} f\,|{\dd w}|\,\lambda_0(\dd L').
                                                   \label{sat}
\end{align}
On a disk restriction larger than the support, the same limit
holds when keeping only the good ball bound of (ii) and a
neighborhood of the arclength graph whose radius tends to zero
sufficiently slowly. On these sets $N_\eta(f)$ is uniformly
bounded and converges along the graph. The bounded convergence
argument uses (i)--(ii). Thus the nonnegative omitted mass tends
to zero by subtraction. By taking $f\ge1$ on a prescribed
compact, this gives the corresponding control integrated in
$\dd^2p\,\pr_\kap^p$ there. No estimate on the size of raw content
on each discarded path is needed.

For fixed $R>2$ take a continuous nonnegative $\chi_R^*$ on the
plane, supported where $R\le u\le2R$ and $|v|\le1$ in the
coordinates $L(u)+v\nn$, and satisfying
$\int_\R\chi_R^*(L(u))\dd u=1$. Weight by
$\int\chi_R^*(T_{z_\eta}p)N_\eta(\dd p)$.
Under \eqref{sampling} this variable tends to one in $L^1$
by \eqref{good}, the graph convergence and compact support
at fixed $R$. Consequently for any bounded Lipschitz function
$F_0$, normalized to have both bounds one,
\begin{align}
 \E_{\pi_\gamma}F_0(D_{\gamma,L})
   =\frac{c_\kap}{Z_\gamma}\int_\C
       \E_{\pr_\kap^p}\!\left[
       G_\gamma(\eta)\chi_R^*(T_{z_\eta}p)F_0(D_{\gamma,L})
                              \right]\dd^2p+o_R(1), \label{mark}
\end{align}
where $o_R(1)$ tends to zero as $\gamma\to0$ for each fixed $R$.
A product with zero weight is set to zero.

Under $\pr_\kap^p$ define $L'$ to be the line through $p$
directed by $E=\e^{i\Theta}$ of the outgoing arm.
By Lemma~\ref{armbound} and its opposite-ray conclusion, the
loop approaches $L'$ in probability in based uniform distance.
For precision about parametrization, the radial path comparison
at the end of that proof gives convergence of the two ordered
arms up to increasing reparametrization. The angle estimate
identifies the direction in that coupling. Translation to bounded
$p$ preserves convergence. By \eqref{sat} the pair with $Q_\eta$
thus approaches the graph over this particular line under the
integrated marked law. It follows that in \eqref{mark} the
weight can be replaced in $L^1$ by
\begin{equation}\label{weight}
         G_0(L')\chi_R^*(T_{z_*}p).
\end{equation}
Indeed only a compact set of $p$ is involved, and the strict
margins and continuity used for \eqref{normalizer} apply on
the good ball event. On the limiting weighted law the good
event and interior choices just used have probability tending
to one. Any bounded extension of the tested variable off this
event gives the same result.

The normalized limiting measure on $(p,\Theta)$ in \eqref{mark}
has the following simple description. Sample $L'$ with law
$G_0\lambda_0/Z_0$, and independently $q$ with density
$\chi_R^*(L(q))\dd q$. Set $p=T_{z_*}^{-1}L(q)$ and $E$ equal
to the tangent of $L'$ in the given orientation. In fact for
fixed direction, decomposing $\dd^2p$ into offset and arclength
gives $\dd s\,\dd q$ because $T_{z_*}$ is an isometry and its
parameter depends only on the line. The angle has density
$1/(2\pi)$ and $c_\kap\to1/2$, which gives precisely
$\lambda_0$. Conditional on the direction, the rotated and
translated pair of arms has a common law independent of
$(L',q)$. This follows from the rotation and translation covariance
of the two-sided whole-plane construction. In particular there
is no growing exceptional-set factor proportional to $R$ in this
normalized experiment.

\subsection{Linearizing the Minimum}
Use coordinates $p+Ew$ before the motion. Then
\[
           T_{z_*}(p+Ew)=L(q)+\ee w .
\]
Choose a smooth extension $\rho_0(w)$ of $\rho(L(0)+\ee w)$
which agrees outside small balls about the finite poles and
satisfies \eqref{testdecay}. We may cut off inside these balls
since the moved loops in $U$ avoid them. In these coordinates
$W_q(w)=\rho_0(q+w)$ and its imaginary derivative at a real
point $r$ is $k(q+r)$.

We explain the errors for fixed $R$ under the normalized marked
experiment. First, the omitted radii
$r=|w|<\e\gamma^M$ cost $O_R(\gamma^{M\beta})$ by
\eqref{good}. Radii $r>\e^{-1}\gamma^{-M}$ cost
$O_R(\gamma^{M(\beta-a_\infty)})$ by the root estimate for
\eqref{normalizer}. The bounds hold for the value and its first
motion derivatives. In the retained band the extra factor
$g(T_z(p+Ew))^{(d-1)/2}$ differs from one by
$O_R(\kap(1+L_\gamma))$, with first derivatives satisfying the
same bound. Integrals of the remaining weights and their
absolute derivatives are bounded there. For example
$|\nabla\rho|(1+|w|)$ has the same decay as $\rho$ at infinity
and the round ball estimate controls its integral relative to
$N_\eta$ on this band, where the extra factor is bounded below.
Thus these replacements have cost $o_R(\gamma)$ in probability.
The classical tails cost $O_R(\gamma^M+\gamma^{Mb})$.

For the value, Lemmas~\ref{minus} and \ref{plus} give
$f_\eta(z_*)=l_0+O_{\PP,R}(\gamma)$. The same two estimates
apply to each first motion derivative of the planar weight at
$z_*$, giving $\nabla f_\eta(z_*)=O_{\PP,R}(\gamma)$ since
the classical derivatives vanish. In detail the derivatives are
linear combinations of translations and rotations of the
argument differentiated once, with coefficients bounded at
fixed $R$. The resulting functions satisfy \eqref{testdecay} by
\eqref{decay}, since the affine velocities grow at most linearly.
For these estimates at a randomly chosen pose, the functions
of $w$ are deterministic given $(L',q)$, independent of the
normalized arms, and bounded in the indicated norms for fixed
$R$. One can apply the estimates for each fixed parameter and
integrate bounded failure probabilities. The radial resampling
in Lemma~\ref{plus} uses rotation-invariant quantities.

Uniform convexity in \eqref{good} bounds $|z_\eta-z_*|$ by
$c^{-1}|\nabla\varphi_\eta(z_*)|$. Taylor's theorem gives a
change of order $O_{\PP,R}(\gamma^2)$ in the minimum value
relative to evaluation at $z_*$. Thus
\begin{equation}\label{lin}
 D_{\gamma,L}
  =\frac{N_+^\circ(W_q)+N_-^\circ(W_q)-l_0}{\gamma l_0}
      +o_{\PP,R}(1).
\end{equation}
Here $\int_0^\infty (W_q(r)+W_q(-r))\dd r=l_0$.
The representation \eqref{lin} is used inside bounded tests
in \eqref{mark}. It requires high probability bounds in the
marked experiment, without a density comparison at scale
$\gamma$ between that law and the original loop law.

\subsection{The Remaining Gaussian}
\begin{proof}[Proof of Theorem~\ref{disp}]
Let
\[
             K(v)=\int_{-\infty}^v\sqrt{v-u}\,k(u)\dd u .
\]
For the incoming arm the Gaussian in \eqref{noise} at fixed $q$
has the form $2\int_0^\infty K(q-4t)\dd B_t$ and variance
$\int_{-\infty}^q K(v)^2\dd v$. This follows by $u=q-r$ and
then $v=q-4t$. For $v\le-2$, scaling the tail gives
$|K(v)|\le C |v|^{-1/2-b}$. For $v\ge2$, subtract the constant
and linear terms of $(v-u)_+^{1/2}$ using \eqref{gdef}.
On $|u|\le v/2$ the remainder is bounded by
$C v^{-3/2}u^2$, and on the complement by
$C(\sqrt v+\sqrt{|u|}+|u|/\sqrt v)$. Integration gives
\[
          |K(v)|\le C v^{-1/2-b}(1+\log v).
\]
Thus $K\in L^2(\R)$. If its norm is zero, continuity gives
$K=0$ everywhere. Integrate $K(v)/\sqrt{x-v}$ over $v<x$.
Fubini is justified by the finite first absolute moment of $k$.
The result is $(\pi/2)\int_{-\infty}^x(x-u)k(u)\dd u$.
Two derivatives give $k=0$. The converse is immediate.

Use \eqref{mark} with the replacement \eqref{weight} and
\eqref{lin}. For each fixed $\epsilon>0$ the probability of an
error larger than $\epsilon$ on replacing the right side of
\eqref{lin} by $Z(W_q)/l_0$ tends to zero in the successive
limits $\lim_{R\to\infty}\limsup_{\gamma\to0}$.
For the outgoing arm this is \eqref{remoteplus}. For the incoming
arm it is \eqref{minusformula} and \eqref{cancelestimate}.
The angle factor $C_\gamma$ in that estimate does not depend
on $R$, since the law of the arm after rotation and translation
is fixed. No independence of the two error terms is required.
The error in a normalized Lipschitz test is bounded by $\epsilon$
plus twice this failure probability. The variances
$l_0^{-2}\int_{-\infty}^q K^2$ tend uniformly to $V_L$ for
$q\in[R,2R]$, so the mixtures of the centered Gaussian laws
converge to $\Nor(0,V_L)$. The left side of \eqref{mark} does
not depend on $R$. Send $\epsilon$ to zero to conclude.
\end{proof}

\section{The Critical Perimeter}\label{critical}
Here we spell out the additional inputs needed to apply the
displacement theorem. They are the sphere and local conditioning
results of \cite{circle}. The calculations in
Sections~\ref{green}--\ref{far} use none of the conditional
perimeter formulas.

\subsection{The Sphere Variables}
Take the round-mean-zero GFF $X$ with covariance
\[
    G_g(w,z)=-\log|w-z|-\tfrac14(\log g(w)+\log g(z))+c_0.
\]
At infinity take the limit in a regular coordinate. Put
$S=\sum_i\chi_i G_g(\cdot,p_i)$ and
$R_\gamma=\e^{\kap c_0/2}\int \e^S{:}\e^{\gamma X}{:}\dd A_g$.
The scaled field $S+\gamma X+t$ has probability proportional to
\[
       \exp\left\{\frac{(\delta-\kap)t-\Lambda \e^t R_\gamma}
                              {\kap}\right\}\dd t\,\PP_X(\dd X).
\]
These are the heavy-sphere conventions of \cite{circle}, following
\cite{lrv}. Let $h=\exp((S+v_*+t_*)/2)$ for the minimizer over
round-mean-zero $v$ and real $t$ of
\[
 \frac1{4\pi}\int|\nabla_g v|^2\dd A_g-\delta t+
                         \Lambda\int \e^{S+v+t}\dd A_g .
\]
The regularity and strict second variation in \cite[\S\S6--7]{circle}
give the metric bounds used here and positive definite Hessians at
smooth stationary lines. For the higher derivatives in \eqref{decay},
rescale a disk of radius comparable to the distance $r$ from a
pole. In the rescaled coordinates $\log\rho+a_i\log r$ is bounded,
and its Laplacian is $\pi\Lambda r^{2-2a_i}$ times the exponential
of twice the bounded function. Interior elliptic estimates iterated
on smaller disks give uniform derivatives through order four.
Invert to treat infinity.

Put $\mu=\Lambda h^2\dd A_g/\delta$ and
$\nu_L=\rho\,|{\dd w}|_L/l_0$. These are probability measures.
On the Cameron--Martin space of round-mean-zero functions with
norm squared $(2\pi)^{-1}\int|\nabla_g v|^2\dd A_g$ set
\[
    \langle u_L,v\rangle=\int v\dd(\nu_L-\mu),\qquad
    \langle K_\mu v,w\rangle=\int vw\dd\mu-\int v\dd\mu\int w\dd\mu .
\]
Finite Green energy and the Sobolev inequality give the
extensions from smooth tests. The sphere variance in log length is
\begin{equation}\label{spherevar}
  \sigma_L^2=\frac1{4\delta}+
    \frac14\langle u_L,(I+\delta K_\mu)^{-1}u_L\rangle .
\end{equation}
The first term comes from the independent area, with Gamma shape
$\delta/\kap-1$ and rate $\Lambda/\kap$. In particular the variance
stays positive in the degenerate case $V_L=0$.

\subsection{Adding the Regular Part}
In angle and offset put
$\mathcal D=\{(\theta,s): n_\theta\cdot B<s<n_\theta\cdot A\}$.
A weak separator is in its closure. At a line missing the
finite poles regularity means $\nabla F\ne0$. At a line through
one finite pole regularity requires nonzero derivative in
the pencil rotating about that pole. A line through at least two
finite poles is nonregular. On the interior of the attainable
interval $F(\ol{\mathcal D})$ the regular contribution is
\[
 \mathcal C^{\rm reg}_{l_0}(f)=\frac1{2|A-B|}
     \int_{\mathcal D\cap\{F=l_0\}}'
       \frac{f(L_{\theta,s})}{|\nabla F|}\dd\cH^1(\theta,s),
\]
where the prime omits stationary lines and incidences with
the finite marks and anchors. We use Corollary 17 of
\cite{circle}, including its localized proof, for convergence
of the density tested away from the finite nonregular set to
this regular contribution, which has positive finite mass.

\begin{proof}[Proof of Corollary~\ref{mainapp}]
The remaining input is \cite[Proposition 18 and Corollary 19,
(9.2)--(9.5)]{circle}. For the same $b_0$ and $l_\gamma$,
the left side of \eqref{profile} equals
\begin{equation}\label{comp}
 J_L b_0(L)\,
 \E_{\pi_\gamma}\Phi\left(\frac{x_\gamma-D_{\gamma,L}}{\sigma_L}\right)
               +o(1),\qquad x_\gamma=\frac{\log(l_\gamma/l_0)}{\gamma}.
\end{equation}
In that calculation polar integration about the random minimizer
gives the Hessian factor in \eqref{sampling}, and the sphere is
sampled independently after moving the loop. Equation \eqref{motion}
agrees with its integral, since a plane isometry has round
derivative $\sqrt{(g\circ T_z)/g}$.

For a standard normal $Z$ independent of $D_{\gamma,L}$ the
expectation in \eqref{comp} is the distribution function of
$D_{\gamma,L}+\sigma_L Z$ at $x_\gamma$. By
Theorem~\ref{disp} the law converges to
$\Nor(0,\sigma_L^2+V_L)$. Its distribution function is continuous,
so convergence of the distribution functions is uniform on $\R$.
This proves \eqref{profile}, also for unbounded $x_\gamma$.

At $x_\gamma=0$ each such contribution is $J_L b_0(L)/2$.
For the final assertion use disjoint cutoffs equal to one near
each nonregular line, and apply the regular result to the
remaining test. Divide by the result for the constant test.
This proves \eqref{answer}.
\end{proof}

The same proof gives a useful extension. When all nonregular
lines are as in \eqref{answer}, the asymptotic density with any
bounded continuous test and moving $l_\gamma\to l_0$ is the sum
of its regular part and the terms in \eqref{profile}. The error
is uniform on each shrinking window about $l_0$, by the sequential
statement. For a window of positive Lebesgue measure one may
therefore average the distribution functions in \eqref{profile}
over that window in ordinary length before normalizing. The
regular part bounds the denominator away from zero.

\section{Checks and Limitations}\label{tests}
\subsection{A Deterministic Driving Function}
One can check the sign and capacity factors in \eqref{R} without
content estimates. Use the smooth driver $ct$ in the chordal
equation. For $v=2\sqrt t$ in a fixed compact subinterval of
$(0,\infty)$ the tip $z_c$ satisfies
\[
       t=\int_{z_c}^0\frac{w}{2-cw}\dd w
          =-\frac{z_c^2}{4}-\frac{c z_c^3}{12}+O(c^2).
\]
Indeed the centered equation is autonomous, and one takes the
upper-half-plane branch continuous at $c=0$. Thus
$z_c=iv+cv^2/6+O(c^2)$ with the same expansion in $C^1$ in $v$
by the implicit function theorem. The speed changes only at
second order. For a test supported in heights inside this interval
the derivative of its weighted arclength over the segment is
$\int (v^2/6) f_x(iv)\dd v$. This agrees with
$\int_0^\infty R_f(t)\dd t$ by integration in the opposite order.

\subsection{The Variance in Fourier Variables}
With $\wh k(\xi)=\int_\R\e^{-i\xi u}k(u)\dd u$ we have
\begin{equation}\label{fourier}
              V_L=\frac1{8l_0^2}
                       \int_\R\frac{|\wh k(\xi)|^2}{|\xi|^3}\dd\xi .
\end{equation}
Indeed \eqref{gdef} and the finite $(1+\epsilon)$-moment
of $|k|$ for $0<\epsilon<b$ give
$\wh k(\xi)=O(|\xi|^{1+\epsilon})$ at zero.
Damp the convolution kernel $\sqrt{r_+}$ on $r>0$ by
$\e^{-\tau r}$, $\tau>0$. Its transform is
$\Gamma(3/2)(\tau+i\xi)^{-3/2}$. Plancherel and dominated
convergence give $L^2$ convergence to the undamped convolution,
identified also pointwise by the decay of $k$. Since
$\Gamma(3/2)^2/(2\pi)=1/8$, this proves \eqref{fourier}.
In particular the answer is unchanged if the direction chosen
for the distant mark is reversed.

A normalization test is especially sensitive here.
Multiplying every tested length by $\exp(c\gamma)$ adds $c$
to the log displacement while keeping its unscaled limit.
The fraction in \eqref{comp} at $x_\gamma=0$ would become
$\Phi(-c/\sqrt{\sigma_L^2+V_L})$. This explains the precision
required in Lemma~\ref{cal}.

For a scalar check take $k(u)=(4u^2-2)\e^{-u^2}$.
Then $\wh k(\xi)=-\sqrt\pi\,\xi^2\e^{-\xi^2/4}$ and
$l_0^2 V_L=\pi/4$. If only the first cancellation in \eqref{gdef}
holds and $\int u k(u)\dd u\ne0$, the integral in
\eqref{fourier} diverges logarithmically at zero. With neither
cancellation it can diverge by a power. This is also why the
proof does not give a fluctuation of the same form at a fixed
nonstationary line.

\subsection{A Reflection-Symmetric Sphere}
In the example of \cite[Proposition 20]{circle}, four equal
charges $\chi\in(1,2)$ lie at $(\pm1,\pm2)$, infinity is
unmarked, $A=(0,R_*)$ and $B=(0,-R_*)$ for large fixed $R_*$.
The horizontal axis $L$ with the upper side on its left is
stationary by the two reflections and strictly minimizing locally
by the second variation. Distant horizontal separators have
smaller length by \eqref{decay}. Reflection gives $k\equiv0$.
Hence for a cutoff equal to one near this line the local density
at $l_0\e^{\gamma x}$ tends to $J_L\Phi(x/\sigma_L)$ for fixed
$x$. In particular the displacement is $o_{\PP}(\gamma)$ in
unscaled log length, even though the area contribution remains
of order $\gamma$. This identifies the local contribution without
asserting that all other lines at this length are regular.

\subsection{Scope}
The motion argument uses a smooth strictly separating minimum
away from finite poles. A stationary pencil through a finite
pole can have a singular transverse derivative. At an anchor
contact a portion of the neighborhood can fail separation.
Neither case is covered by \eqref{profile}. A pole at the fixed
root is allowed by \eqref{M}. The loop statements concern the
conditional mean length measure and the continuous perimeter
kernel of \cite{circle}. They do not assert a central limit theorem
in an arbitrary unit of Euclidean Minkowski content.

\Needspace{12\baselineskip}
\begingroup
\raggedright

\endgroup

\begin{thebibliography}{99}
\label{refs}
\setlength{\itemsep}{4pt}\setlength{\parsep}{0pt}
\bibitem{ap} O. Abuzaid and E. Peltola.
\emph{Large deviations of SLE(0+) variants in the capacity parameterization}.
\arx{2503.02795v3}.
\bibitem{ft} Y. Fan and Z. Tu.
\emph{Large Deviations for Quantum Disks and the SLE Loop Measure}.
\href{https://hexagonmath.org/2612.06959v3}{Hexagon 2612.06959v3},
\href{https://aixiv.online/abs/2612.09859}{indexed abstract}.
\bibitem{hughes} L. Hughes. \emph{Large deviations for
$\mathrm{SLE}_\kap$ loops via conformal welding of quantum discs}.
\href{https://arxiv.org/pdf/2612.37260}{arXiv\,2612.37260}.
\bibitem{lrv} H. Lacoin, R. Rhodes and V. Vargas.
\emph{The semiclassical limit of Liouville conformal field theory}.
\href{https://doi.org/10.5802/afst.1713}{Ann. Fac. Sci. Toulouse
Math. 31 (2022), 1031--1083}. \arx{1903.08883v1}.
\bibitem{lr} G. F. Lawler and M. A. Rezaei.
\emph{Minkowski content and natural parameterization for the
Schramm--Loewner evolution}. \arx{1211.4146v2}.
\bibitem{ps} E. Powell and A. Sep\'ulveda.
\emph{An elementary approach to quantum length of SLE}.
\href{https://doi.org/10.2140/pmp.2026.7.175}{Probability and
Mathematical Physics 7 (2026)}. Numbering from \arx{2403.03902v2}.
\bibitem{sw} S. Sheffield and M. Wang.
\emph{Field-measure correspondence in Liouville quantum gravity
almost surely commutes with all conformal maps simultaneously}.
\arx{1605.06171}.
\bibitem{circle} D. Wu.
\emph{Rooted SLE at a Prescribed Quantum Perimeter}.
\href{https://hexagonmath.org/2612.12290v1}{Hexagon 2612.12290v1} (2026).
\bibitem{decomp} D. Zhan. \emph{Decomposition of Schramm--Loewner
evolution along its curve}. \arx{1509.05015}.
\bibitem{zhan} D. Zhan. \emph{SLE loop measures}.
Probab. Theory Related Fields 179 (2021), 345--406.
Numbering from \arx{1702.08026v4}.
\end{thebibliography}
\end{document}